\documentclass[12pt,oneside]{article}
\usepackage[a5paper,hmargin=21mm,top=21mm,bottom=24mm]{geometry}
\usepackage{amsfonts,amsmath,amsthm,amssymb}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Undecidable outcomes in a fixed four-heap invariant game}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\WW}{\mathcal N}
\newcommand{\DD}{\mathcal D}
\newcommand{\code}[1]{v_{#1}}
\newcommand{\inc}{\operatorname{inc}}
\newcommand{\dec}{\operatorname{test}}
\newcommand{\out}{\operatorname{out}}
\title{Undecidable outcomes in a fixed four-heap invariant game}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Four heaps suffice for an impartial game with undecidable outcome, even if only the size of one pile varies. A move adds a vector from a fixed finite list whenever all resulting coordinates are nonnegative. Infinite play is a draw. The previous-player and next-player winning sets are both complete among computably enumerable sets. The draw set is complete among their complements. Two complementary piles implement a finite control with exact equality tests. On the resulting invariant region one computable positional policy is optimal from every position, despite the undecidability of its value. We give quantitative bounds on the construction, an exact analysis of finite winning times and a reproducible implementation.
\end{abstract}
\clearpage\tableofcontents
\section{The question about one position}
A player adds one of finitely many vectors to the current position. The boundary of the nonnegative orthant supplies the entire legality test. If the sum of coordinates decreases at every step, any starting position gives a finite game tree. Computing the outcome may cost considerable time. Still, one can simply work up the tree.

Larsson and W\"astlund \cite{LW} asked what happens to this individual-position problem on dropping the decrease assumption. Their last question allows the total to increase and includes the possibility of a draw. This change has two effects. A heap can now serve as an unbounded register. Also, a computation that never stops can be represented directly by an infinite play. A difficulty with this idea is that an instruction testing a register for zero appears to require a different legality rule. A vector legal at zero remains legal when the register increases.

\begin{theorem}\label{main}
There are a finite set
\[
 M\subset\ZZ^4\setminus\{0\},
\]
a positive integer $K$ and two different integers $s,t$ in $[0,K]$ with the following properties. Write
\[
 A_u(n)=(u,K-u,n,0).
\]
For a single computably enumerable complete set $H\subseteq\NN$ the outcomes are
\[
\begin{array}{c|cc}
 &n\in H& n\notin H\\ \hline
 A_s(n)&\PP&\DD\\
 A_t(n)&\WW&\DD .
\end{array}
\]
The first two heaps together never increase. On the region where their sum belongs to $\{0,K\}$ a single computable positional policy achieves the optimal outcome against optimal opposition for either player. It guarantees a win whenever one is available and prevents a loss whenever possible.
\end{theorem}

Here $\NN$ includes zero. A position of type $\PP$ is a loss for the player to move, $\WW$ is a win for that player, and $\DD$ is a draw under optimal play. A positional policy selects an option at each nonterminal position without using the history. We order win above draw above loss. We use computable many-one reductions throughout.

In particular the fixed rules answer the last question of \cite{LW} negatively. All three outcome classes on the full orthant attain their respective upper bounds in the first level of the arithmetic hierarchy. A consequence for strategies is worth stressing. Even observing both players follow a known optimal algorithm from the specified position need never reveal whether the outcome is a draw.

\subsection{What enters the construction}
The proof has three separate ingredients.

\begin{enumerate}
\item A finite list of vectors can simulate state changes on two heaps of fixed combined size. A move used in a wrong state either fails its legality test or offers the opponent a win in one move.
\item At the intermediate step of a zero branch, a player can erase the control heaps if the tested register is positive. Erasure ends play at once. Thus choosing a false branch always gives away a win.
\item Every simulated instruction takes two moves. This fixes which player is about to move when the simulation reaches its halt state. The halt state itself can have legal moves. The opponent wins immediately after each.
\end{enumerate}

The distinction in the third item affects the exact stopping time. We keep track of it in the proof. We also characterize every outcome on the region in Theorem~\ref{main}, including intermediate states entered with arbitrary register contents.

\subsection{Nearby decision problems}
Larsson and W\"astlund use extra heaps to simulate modular rules and compare losing sets of terminating games. Equality of entire sets quantifies over infinitely many inputs. Their equivalence theorem does not require that the outcome on one input be uncomputable. Gurvich and Vyalyi \cite{GV} study computational hardness for multidimensional subtraction games. A finite though exponentially large search and a search with no computable stopping bound give different decision problems.

Long \cite{Long} studies undecidability of eventual periodicity for finite octal games. There one asks about the tail of a sequence, allowing splitting moves. Here the number of heaps remains fixed during play and we ask about a single entry. In particular our nonperiodicity conclusions below follow from undecidability of individual entries in an effectively specified sequence.

Two further comparisons help delimit the claim. In Long's binary rewrite games \cite{Rewrite}, words strictly shorten. A starting word therefore has a computable outcome even when deciding regularity of the full winning language over a family is undecidable. In the symmetric three-move subtraction games studied by Chakrawar \cite{Chakra}, the moves remove nonnegative amounts and decrease the total. Explicit nim-values in such families address a finer invariant on terminating plays. Our four counts may increase in total and we classify win, loss and draw without assigning a nim-value.

Counter machines provide the classical computational mechanism \cite{Minsky}. There is a substantial literature on games with counters and control states. In particular the use of adversarial responses to enforce a computation is familiar from counter reachability games, for example the integer-grid setting of \cite{Robot}. Our only winning objective is to leave the other player without a legal move. Both players have the same vectors and there is no explicit control state. The conversion to this setting and its cost are the focus here.

\section{Finite certificates and infinite play}
Let $O(x)$ denote the set of options of $x$. In a vector game it is the finite set
\[
 \{x+m:m\in M,\ x+m\in\NN^d\}.
\]
The next arguments apply to any countable graph with finite option sets. Loops in the graph are allowed. A play ending at a vertex with no options is lost by the player on turn there. An infinite play is a draw regardless of repetitions.

\subsection{The inductive definition}
Set $P_{-1}=N_{-1}=\varnothing$ and, for $j\geq 0$, let
\begin{align*}
 P_j&=\{x:O(x)\subseteq N_{j-1}\},\\
 N_j&=\{x:O(x)\cap P_{j-1}\ne\varnothing\}.
\end{align*}
These are cumulative stages. Put
\[
 \PP=\bigcup_j P_j,\qquad \WW=\bigcup_j N_j,
 \qquad \DD=(\PP\cup\WW)^c .
\]
For a position in either union let $r(x)$ denote its first stage, and put $r(x)=\infty$ elsewhere.

\begin{lemma}\label{rank}
The two unions are disjoint. They obey the local rules
\begin{align*}
 x\in\PP &\iff O(x)\subseteq\WW,\\
 x\in\WW &\iff O(x)\cap\PP\ne\varnothing .
\end{align*}
For $x$ in $\PP$ with a nonempty option set,
\[
 r(x)=1+\max_{y\in O(x)}r(y).
\]
For $x$ in $\WW$,
\[
 r(x)=1+\min_{y\in O(x)\cap\PP}r(y).
\]
Terminal positions have rank zero.
\end{lemma}
\begin{proof}
Both stage sequences increase by monotonicity, starting from empty sets. An intersection at stage $j$ gives a child in the intersection at $j-1$, an impossibility by induction. Monotonicity then excludes intersections at different stages as well.

For the first local rule, if every option belongs to $\WW$, the finitely many witnessing stages have a common bound. For no options the condition holds at stage zero. The other rule uses just one witness. The forward directions follow directly from the recursions. The least possible witnessing stages give the two formulas.
\end{proof}

\begin{prop}\label{value}
The three classes have the game meanings stated in the introduction. On a decisive position $r$ is the minimum number of moves in which the winning player can guarantee termination with a win, counting moves of both sides.
\end{prop}
\begin{proof}
The assertions for a win in at most $j$ moves follow simultaneously by induction. At a nonterminal losing node the bound must hold after every choice of the losing player. At a winning node the winner chooses one child. At a terminal node the game has already ended. This gives precisely the two stage recursions.

A vertex outside the unions has no option in $\PP$ and at least one option outside $\WW$, hence a child outside both. Each player can stay in this third class unless the other chooses a decisive option. Such an option is in $\WW$ and gives the responding player a finite win. This proves the draw assertion and excludes any remaining unbounded winning cases.
\end{proof}

For later use, a position that can move to a terminal vertex has rank one. A vertex with one or more options, all of rank one, has rank two. A decisive vertex has even rank in $\PP$ and odd rank in $\WW$ by Lemma~\ref{rank} and induction.

\subsection{The upper bound}
For a finite list of integer vectors the option set can be generated effectively and exhaustively. On input $x,j$ evaluate the two stage recursions to depth $j+1$. Each recursive call decreases the stage parameter. Hence stage membership is decidable uniformly even when both $M$ and the dimension are inputs.

It follows that both $\PP$ and $\WW$ are computably enumerable (c.e.), or $\Sigma^0_1$. Their union is c.e., so $\DD$ is co-c.e., or $\Pi^0_1$. This argument gives a semidecision procedure for either type of win. It leaves no finite deadline for deciding a draw.

\subsection{Paths with costly deviations}
The following elementary observation will turn a local check on vectors into a global statement about an infinite game.

\begin{lemma}\label{path}
Suppose $x_0,x_1,\ldots$ is a path and at every step every option other than the displayed successor has rank one. If the path is infinite, all its vertices are drawn. If it ends at $x_L\in\PP$ of rank $b\in\{0,2\}$, then
\[
 r(x_i)=b+L-i,\qquad 0\le i\le L.
\]
In this formula $\PP$ corresponds to $L-i$ even.
\end{lemma}
\begin{proof}
On a finite path argue backwards. If the successor belongs to $\PP$ it is the only such option. If it belongs to $\WW$ its rank is at least one and therefore at least that of every other option. In both cases Lemma~\ref{rank} adds one to its rank and reverses its type.

On an infinite path suppose some vertex has finite rank and choose a least finite rank among all occurrences. It cannot be zero since a successor exists. At a $\PP$ vertex every option has smaller rank. At a $\WW$ vertex a smaller-rank $\PP$ option exists, and this option can only be the displayed successor. Either case contradicts the choice.
\end{proof}

There is no distinctness hypothesis on this path. In particular the infinite case treats a loop and an unbounded computation identically. An infinite path by itself says little about optimal play. The condition on deviations supplies the missing strategic information.

\section{Two registers and one input}
We include the machine simulation to specify its input convention. A general statement about universal machines could leave open whether only one varying register suffices.

\subsection{Instructions}
An $m$-register machine has a finite set of labels, a start label and a halt label. Registers are nonnegative integers. Each nonhalting label bears one instruction
\begin{align*}
 &\inc(c,q'),\\
 &\dec(c,q^+,q^0).
\end{align*}
The first adds one to register $c$ and goes to $q'$. The second tests register $c$. If positive, it subtracts one and goes to $q^+$. If zero, it goes to $q^0$ without changing the registers. An unconditional jump can use an increment followed by a test on the same register, restoring it. Loops with finitely many return addresses can therefore be expanded into these instructions.

\begin{lemma}\label{machine}
There exists one two-register machine $U$ for which
\[
 H=\{n:U\text{ halts on }(q_0,n,0)\}
\]
is c.e.-complete. For each c.e.\ set $W$ there is a computable $f$ such that
\[
 k\in W\iff 2^{f(k)}\in H.
\]
\end{lemma}
\begin{proof}
Take a universal Turing interpreter on unary input $j$. It decodes $j$ as a pair $(e,x)$ using a computable pairing with computable inverse and simulates machine $e$ on input $x$, halting exactly if that machine halts \cite{Turing}. Its domain is c.e.-complete since one can fix the first component to be an index of a semidecider for $W$. Undecidability follows by diagonalization. A decider would allow a machine on $i$ to loop when machine $i$ halts on $i$ and halt otherwise. Applying it to its own index gives a contradiction.

First implement the interpreter with finitely many registers. Use a two-way infinite tape with current symbol in control and a stack on either side. The top is the symbol nearest the head. A pop of an empty stack gives a blank and leaves the stack empty. Extra stored blanks do no harm.

Choose a base $B$ larger than the alphabet size. Give each symbol a distinct digit from $\{1,\ldots,B-1\}$. A stack with top-first digits $d_0,\ldots,d_{a-1}$ has value
\[
 z=\sum_{i<a}d_iB^i.
\]
Pushing $d$ gives $Bz+d$. Drain the register by tests into a scratch register, adding $B$ for each unit drained. Transfer back and add $d$. Popping drains one unit at a time, tracking the residue modulo $B$ in control and adding one to scratch at each wrap. Transfer the quotient back and return the residue. Residue zero on valid contents means the stack was empty. Each operation leaves scratch zero.

From $j$ in the first register and zeros elsewhere push $j$ input symbols onto the right stack while consuming the first register. The interpreter can start just left of the input. Moving right pushes the written symbol onto the left stack and pops the right into control. Moving left exchanges these roles. Staying put changes only the control. The stack procedures terminate on every finite content, so this gives a finite-register machine with the required domain.

For the second simulation use distinct primes $p_1=2,p_2,\ldots,p_m$. Store the registers $a_i$ at each instruction boundary as
\[
 X=\prod_i p_i^{a_i},\qquad Y=0.
\]
To increment $a_i$ drain $X$ into $Y$ at rate $p_i$ and transfer back. To test, compute the quotient in $Y$ and the residue $r$ in control by the same draining procedure used for a stack pop, with base $p_i$. If $r=0$, transfer $Y$ back at rate one and select the positive branch. Otherwise transfer back at rate $p_i$, add $r$ and take the zero branch. Unique factorization proves the correctness of the test and the update. Each prime is fixed, so finite control suffices. These loops terminate and restore $Y=0$.

The unary input $j$ therefore becomes $(2^j,0)$. This proves hardness on the asserted subsequence. Simulation semidecides halting even on other inputs, proving membership.
\end{proof}

This is the classical counter-machine method \cite{Minsky}. No recognition of powers of two in the game is required. A reduction landing on the indicated subsequence proves hardness for the whole linear input ray.

\begin{prop}\label{pair}
For disjoint c.e.\ sets $E,F$ there is a two-register program with two halt labels such that on $(2^k,0)$ it reaches the first for $k\in E$, the second for $k\in F$ and neither otherwise.
\end{prop}
\begin{proof}
Alternate single steps of two semideciders and give the two positive answers distinct exits. The two simulations just described preserve the exits separately. Disjointness precludes competing positive answers.
\end{proof}

\section{Reading a state from two heaps}
Pick distinct integer marks $\code\sigma\in[0,K]$ for the symbols $\sigma$ of a finite set $\Sigma$ of size $m\ge2$. Write $V$ for their set. A pair of heaps $(S,S')$ is live if $S+S'=K$ and dead if $S=S'=0$. A live pair is coded when $S\in V$. The representation is
\[
 \sigma\longleftrightarrow
 (\code\sigma,K-\code\sigma).
\]
The live pairs form an antichain in coordinatewise order. This makes an exact equality test possible despite monotonicity of legality.

\subsection{Erasing a specified state}
For $0\le u\le K$ let
\[
 E_u=(-u,-(K-u)).
\]
At $(s,K-s)$ legality means
\[
 s\ge u,\qquad K-s\ge K-u,
\]
or $s=u$. The move produces the dead pair. With two more register heaps, appending $-e_c$ to $E_u$ further requires register $c$ to be positive. Here $e_c$ denotes a standard basis vector in $\ZZ^2$. Thus a single vector tests both a state and positivity, consuming the state and one register unit.

Every other move will have control part $(d,-d)$ with $d\ne0$. Neither such vectors nor an $E_u$ are legal at a dead pair. Erasure therefore wins independently of the register contents. This explains why even register-changing steps will require a nonzero control shift.

\subsection{Protecting shifts}
The control shift for $\sigma\to\tau$ is
\[
 d=\code\tau-\code\sigma.
\]
It may be legal at another coded pair. We require that if so it leaves the code.

\begin{lemma}\label{sidon}
Suppose the positive differences of marks are all distinct as the ordered pair of larger and smaller marks varies. If $\sigma\ne\tau$ and
\[
 \code\rho+\code\tau-\code\sigma=\code\pi,
\]
then $\rho=\sigma$ and $\pi=\tau$.
\end{lemma}
\begin{proof}
Two nonzero signed differences agree. If negative reverse both ordered pairs. Uniqueness gives the result.
\end{proof}

One choice is $\code{\sigma_j}=2^j$ for $0\le j<m$ with $K=2^{m-1}$. In a positive difference
\[
 2^i-2^j=2^j(2^{i-j}-1),\qquad i>j,
\]
the exact power of two determines $j$ and then the value determines $i$. This choice makes the proof immediate but creates a large interval of unoccupied locations.

\subsection{Quadratic size}
We use the classical Erd\H os--Tur\'an ruler construction, see \cite{Ruler}. The verification fixes the parameter sizes.

\begin{prop}\label{ruler}
For $m\ge2$ take an odd prime $m\le p<2m$ and define
\[
 b_i=i^2\bmod p,\quad v_i=2pi+b_i,
 \quad 0\le i<m
\]
with $0\le b_i<p$. The marks satisfy Lemma~\ref{sidon} and one can take $K=v_{m-1}<4m^2$.
\end{prop}
\begin{proof}
Bertrand's postulate supplies the prime, including $p=3$ when $m=2$. Consecutive marks increase since $b_i$ changes by at least $-(p-1)$. Suppose $v_i-v_j=v_k-v_l>0$. Then
\[
 2p((i-j)-(k-l))=(b_k-b_l)-(b_i-b_j).
\]
The right side has magnitude at most $2p-2$, so $i-j=k-l=a$ with $0<a<p$. Reducing the residue equality modulo $p$ gives
\[
 a(i+j)\equiv a(k+l)\pmod p.
\]
Cancel $a$. Since $2$ is invertible modulo $p$, equal differences and congruent sums imply $i\equiv k$ and $j\equiv l$. All indices lie in $[0,p-1]$, proving equality. Finally
\[
 K\le 2p(m-1)+p-1<2pm<4m^2 .
\]
\end{proof}

A scheme requiring all pairs to have distinct positive differences needs $\binom m2$ distinct integers in $[1,K]$. This gives a quadratic lower bound under that requirement. An arbitrary simulation need only support the actual transitions of its program, so the bound does not extend by this argument to all simulations.

\section{The finite list of vectors}
Fix a two-register machine with at least one instruction. We specify an algorithm producing the entire list.

\subsection{Expanding labels}
Include every original label in $\Sigma$. For each increment at $q$ use one fresh symbol $i_q$. For each test use two fresh symbols $p_q,z_q$. All these symbols are distinct. An arc carries a register displacement $\delta\in\ZZ^2$.

For $\inc(c,q')$ include
\[
 q\xrightarrow{+e_c}i_q
 \xrightarrow{0}q'.
\]
For $\dec(c,q^+,q^0)$ include
\begin{align*}
 q&\xrightarrow{-e_c}p_q\xrightarrow{0}q^+,\\
 q&\xrightarrow{0}z_q\xrightarrow{0}q^0.
\end{align*}
No arc leaves the halt label. Every arc has distinct endpoints even for an instruction returning to itself. The first step of each path incorporates the entire register update.

\subsection{Three classes of vectors}
Use $\oplus$ for concatenation. Select the marks using Proposition~\ref{ruler}. The game has the following moves.
\begin{enumerate}
\item For each arc $\sigma\xrightarrow{\delta}\tau$ include
\[
 (d,-d)\oplus\delta,\qquad d=\code\tau-\code\sigma .
\]
\item For each test of $c$ at $q$ include
\[
 E_{\code{z_q}}\oplus(-e_c).
\]
\item For every integer $u\in[0,K]$ outside $V$ include
\[
 E_u\oplus(0,0).
\]
\end{enumerate}
Call these shifts, challenges and erasures respectively. The last two erase the control pair. There are no state-dependent restrictions on which vectors may be attempted.

\begin{prop}\label{cost}
For $a$ increments, $b$ tests and one halt, the number of symbols is $m=2a+3b+1$. The list contains
\[
 2a+4b+b+(K+1-m)=K+2b
\]
distinct vectors. Each register displacement has $\ell^1$ norm at most one. Each control coordinate has magnitude at most $K$. The construction takes polynomial time in the length of the instruction table.
\end{prop}
\begin{proof}
There are $a+2b$ extra symbols and twice as many arcs. Each intermediate symbol has one incoming and one outgoing arc, so arc endpoints determine the arc. Lemma~\ref{sidon} gives distinct shifts. Other vectors have control sum $-K$ and distinct first coordinates. Counting proves the formula. The coordinate bounds are immediate. Trial division up to $2m$ suffices for finding the prime. The erasure list takes a scan of a quadratic interval.
\end{proof}

Every vector has a negative coordinate, including an increment. The total of all four heaps can nevertheless rise by one. The nonincreasing quantity is the sum of the first two heaps, leaving both registers unbounded.

\subsection{The full live region}
Write
\[
 [\sigma;x]=(\code\sigma,K-\code\sigma,x_1,x_2)
\]
for a coded position with $x\in\NN^2$. The union of live and dead regions is closed under all legal moves, including arbitrary sequences of deviations. Shifts preserve the control sum, erasing moves reduce it by $K$ and dead positions have no moves.

\begin{lemma}\label{penalty}
Every live position with $S\notin V$ has rank one. So does $[z_q;x]$ when $x_c>0$ for the register tested at $q$. At any coded position a legal shift intended for a different symbol leads to rank one.
\end{lemma}
\begin{proof}
Use the erasure at $u=S$ in the first case and the challenge at $\code{z_q}$ in the second. Both give dead positions. In the third case Lemma~\ref{sidon} excludes a coded target and the shift preserves liveness, reducing to the first case.
\end{proof}

\begin{lemma}\label{honest}
At any coded position other than a halt or a challengeable $z_q$, exactly one of the following prescribed continuations applies. Every legal option apart from the prescribed successor has rank one.
\begin{enumerate}
\item At an increment use the arc to $i_q$.
\item At a test use the arc to $p_q$ if $x_c>0$, and the arc to $z_q$ if $x_c=0$.
\item At a remaining intermediate symbol use its outgoing arc.
\end{enumerate}
At halt every legal option has rank one.
\end{lemma}
\begin{proof}
The complementary pair excludes every erasure at a code. It excludes challenges except at their designated symbols, where by hypothesis the register test fails. Wrong-source shifts are covered by Lemma~\ref{penalty}.

At the correct source the control heaps always suffice. Increment is legal. On a positive test the zero claim would enter $z_q$ without changing the positive register, giving a rank-one option. On a zero test the decrement is illegal. The outgoing arc of every intermediate symbol has zero register displacement. At halt there is no correct-source shift. This exhausts the vector list.
\end{proof}

\section{Outcome, rank and policy}
For each original configuration $(q,x)$ let $T(q,x)$ be the number of instructions before halting, or $\infty$ if the program never halts. For a halt configuration $(h,y)$ let
\[
 b(y)=
 \begin{cases}
 0& O([h;y])=\varnothing,\\
 2& O([h;y])\ne\varnothing .
 \end{cases}
\]
This last test is finite even though computing $y$ from a start input may be impossible.

\begin{theorem}\label{classify}
On the live and dead regions of the constructed game, all outcomes and ranks are given by the following rules.
\begin{enumerate}
\item Dead positions have rank zero. Uncoded live positions and challengeable intermediate positions have rank one.
\item Every original label has type $\PP$ or $\DD$. At a finite halt time $T(q,x)$ with final registers $y$,
\[
 r([q;x])=2T(q,x)+b(y).
\]
At an infinite halt time the rank is infinite.
\item At every remaining intermediate symbol $\sigma$ with outgoing arc to $q$ the type is $\WW$ or $\DD$ and
\[
 r([\sigma;x])=1+r([q;x]),
\]
where $1+\infty=\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
The first item follows from deadness and Lemma~\ref{penalty}. At halt, Lemma~\ref{honest} and Lemma~\ref{rank} give type $\PP$ of rank $b(y)$. At any nonhalting label follow the two prescribed arcs. They apply the machine update exactly and never visit a challengeable symbol. Concatenation gives a path of length $2T$ to halt or an infinite path, with all other options of rank one. Apply Lemma~\ref{path}. The same argument starting one step earlier at an intermediate symbol gives the third item, even when that symbol could never have been reached by a correct computation from the chosen start label.
\end{proof}

\subsection{An algorithm for play}
There is no need to evaluate $T$ to play. Use the following order of priority at each nonterminal vertex of the closed region.
\begin{enumerate}
\item If the pair is uncoded erase it. If a challenge is available take it.
\item At a remaining nonhalt code take the prescribed successor of Lemma~\ref{honest}.
\item At a halt code choose the first legal vector in any fixed ordering.
\end{enumerate}
Detection of terminal positions amounts to a finite scan. One can extend this procedure to a total algorithm on nonterminal positions in the entire orthant by choosing the first legal vector outside the closed region. No optimality claim there is needed.

\begin{prop}\label{policy}
This positional policy is optimal simultaneously from every live or dead position. It attains the minimum guaranteed winning time on winning positions and the maximum guaranteed delay on losing positions.
\end{prop}
\begin{proof}
On a winning position of rank one the policy either ends play immediately or follows the prescribed arc to a terminal halt. Indeed at a remaining intermediate vertex of rank one the successor has rank zero by Theorem~\ref{classify}. At larger winning ranks the only winning continuation goes to the prescribed $\PP$ successor. At a nonterminal losing position the chosen successor has maximum rank among all options by Lemma~\ref{honest}, since every alternative has rank one. This includes the halt case in which all choices tie. Induction on rank proves both timing assertions.

At a draw the chosen successor is drawn, and every other option is winning for the player who receives it. Thus a player following the policy either stays on a drawn path forever or receives and converts a finite winning opportunity. This proves the guarantee against arbitrary opposition.
\end{proof}

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{main}]
Start with $U$ of Lemma~\ref{machine}. Add one fresh increment instruction, never entered from the original program, targeting the original start label $q_0$. Its new intermediate symbol $i$ has an unconditional arc to $q_0$ with no register effect. Take
\[
 s=\code{q_0},\qquad t=\code i.
\]
The construction treats these as distinct. The unused increment changes no computation from $q_0$ and permits entry at $i$ with arbitrary contents. In particular the starting register value at $i$ need not have been produced by an increment.

By Theorem~\ref{classify} on $(n,0)$ the first label loses exactly on $H$ and draws otherwise. The intermediate label wins exactly on $H$ and draws otherwise. The sum assertion follows directly from the list, and Proposition~\ref{policy} proves the policy claim.
\end{proof}

\begin{cor}
For this fixed $M$, both $\PP$ and $\WW$ are $\Sigma^0_1$-complete and $\DD$ is $\Pi^0_1$-complete. The set of decisive positions is $\Sigma^0_1$-complete. These assertions remain true when restricted to the union of the two rays.
\end{cor}
\begin{proof}
Use $A_s$ to reduce $H$ to $\PP$ and to the decisive set and $H^c$ to $\DD$. Use $A_t$ to reduce $H$ to $\WW$. The two rays have decidable union and the stage upper bounds apply there.
\end{proof}

A draw on these rays means that even if play can terminate by a deliberate mistake, neither player can force a win. Existence of some infinite continuation and inability to force a win are different predicates. A single option to a terminal vertex suffices to make the player on turn a winner, irrespective of other infinite paths.

\section{Consequences for effective descriptions}
\subsection{Finite horizons}
A possible decision method is to choose a horizon from the input, certify one of the two winning classes within it, and report a draw if neither succeeds. The following quantifies what goes wrong.

\begin{prop}
For every total computable $g:\NN\to\NN$ there are infinitely many $n\in H$ such that
\[
 r(A_s(n))>g(n).
\]
The same holds with $A_t$.
\end{prop}
\begin{proof}
If there were only finitely many exceptions to the bound on halting inputs, a fixed finite table could store their exact ranks. Increasing the bound using this table would give a computable horizon sufficient on every halting input. Testing for the appropriate finite-stage outcome at that horizon decides $H$. The argument is an existence contradiction and does not require a procedure for finding the table.
\end{proof}

This also rules out a computable bound on the size in bits of the shortest positive certificate in any decidable finite-string proof system sound and complete for membership on the ray. A bound would allow exhaustive search through the finitely many strings of permitted length. The claim concerns a bound in terms of the input alone. Given a finite stage, deciding the stage remains entirely effective.

\subsection{Spatial truncation}
Let $L(n)$ be the largest register value on the prescribed computation from $A_s(n)$ up to the first visit to the halt label, for $n\in H$. This maximum includes the initial contents and both registers.

\begin{prop}
No total computable function of $n$ bounds $L(n)$ on $H$, even with finitely many exceptions.
\end{prop}
\begin{proof}
Absorb any finite exceptions into a table as before. With a bound $B(n)$, simulate the deterministic program until it halts, leaves the box $[0,B(n)]^2$, or repeats a configuration. The number of possible configurations inside is at most
\[
 |Q|(B(n)+1)^2 .
\]
Exit would certify nonhalting by the assumed bound, and repetition certifies it by determinism. This decides $H$.
\end{proof}

A sequence of ever larger exact finite searches can still enumerate all wins. What fails is a uniform effective point at which further spatial expansion is known to be unnecessary.

\subsection{Periodic and logical descriptions}
A subset of $\NN$ with an eventually periodic membership sequence is decidable. Store a finite prefix and one period, and use division with remainder. Thus on the first ray neither the losing set nor the draw set is eventually periodic. On the second the corresponding assertion holds for winning and draw.

More generally none of the three global outcome classes has a finite semilinear description. Indeed membership in a linear set
\[
 b+\NN v_1+\cdots+\NN v_k,\qquad
 b,v_i\in\NN^4,
\]
can be decided by deleting zero generators and bounding each remaining coefficient by the sum of coordinates of the query. A finite union is still decidable. This proof needs no effectiveness assumption about finding the description from $M$.

Likewise a finite automaton reading a fixed effective encoding of positions cannot recognize any of the three classes on the whole orthant. If one uses unary lengths on the rays this conclusion agrees with nonperiodicity. The decidability argument also applies to binary representations without requiring any special periodicity theorem.

\subsection{Two disjoint positive answers}
The two rays above place complementary roles on separate inputs. A variation permits both kinds of win to occur on one ray. It has a consequence for partial decision procedures even under a promise of termination under optimal play.

\begin{theorem}\label{disjoint}
For any two disjoint c.e.\ sets $E,F$ there is a four-heap game and a fixed $s$ with
\[
 \out(A_s(2^k))=
 \begin{cases}
 \PP&k\in E,\\
 \WW&k\in F,\\
 \DD&k\notin E\cup F.
 \end{cases}
\]
The same bounds of one unit on the register displacement and nonincrease of the control sum apply.
\end{theorem}
\begin{proof}
Use Proposition~\ref{pair}. Keep the first halt as a label without outgoing arcs. Give the second halt label a single arc of displacement zero to the first halt. Represent this arc by one shift without subdividing it. Its endpoints are distinct, and the distinct-difference proof applies unchanged. At the second halt this shift leads to a $\PP$ position while all other legal options have rank one. At the first halt all options have rank one. The extra shift may change whether the first halt is terminal but does not change its outcome.

A computation reaching the first exit now takes an even number of shifts to the first halt. One reaching the second exit takes an odd number to the same halt. Infinite computations still follow a path with only rank-one deviations. Apply Lemma~\ref{path} in the three cases.
\end{proof}

\begin{cor}
One fixed game has no total computable binary predictor agreeing with the winner on every decisive position of its input ray, even if either prediction is allowed on draws.
\end{cor}
\begin{proof}
Enumerate partial computable functions $\varphi_i$ with integer outputs and take
\[
 E=\{i:\varphi_i(i)=0\},\qquad
 F=\{i:\varphi_i(i)=1\}.
\]
These sets are disjoint and c.e. A total predictor would yield a total computable function $g$ on $i$ taking value one for a prediction of $\PP$ on $A_s(2^i)$ and zero otherwise. At an index $j$ of $g$, if $g(j)=0$ then $j\in E$ and the predictor should give one. If $g(j)=1$ then $j\in F$ and it should give zero.
\end{proof}

There is a partial computable predictor that terminates on every promised decisive input. Simply run both stage searches together. It is the demand for an answer also off the promise, even an arbitrary answer, that produces the contradiction.

\section{Decidable regions and dimensions}
The construction uses two unbounded coordinates and two bounded coordinates. We give elementary comparisons to explain the role of each type of resource.

\subsection{No terminal vertex}
If $M$ contains any coordinatewise nonnegative vector, every position is drawn. That vector is always legal. There are no terminals, so induction keeps both stage sets empty. A position-dependent choice of some legal move everywhere would give the same conclusion. In these vector games the origin is a useful test, since any move legal there is nonnegative and hence legal everywhere.

\subsection{A single heap}
If there is no positive move in one dimension, every move strictly decreases the heap. The empty list gives only losses. Otherwise let $a$ be the largest permitted subtraction and let $D$ be the set of permitted subtraction sizes. A bit $w_n$ records whether $n$ is winning. For $n\ge a$,
\[
 w_n=1-\prod_{d\in D}w_{n-d}.
\]
For smaller sizes restrict the product to $d\le n$ and use the empty product one. By induction all positions are decisive and the recurrence computes the outcome. Once $a$ bits are known, successive windows of $a$ bits evolve by one fixed function on a set of size $2^a$. Repetition gives eventual periodicity. Together with the previous case this proves decidability in one dimension.

\subsection{A positive weight}
\begin{prop}\label{weight}
If a vector $w$ with strictly positive coordinates satisfies $w\cdot m\le0$ for all moves, every position has a decidable outcome, including possible draws.
\end{prop}
\begin{proof}
From $x$ every reachable $y$ satisfies
\[
 0\le y_i\le (w\cdot x)/w_i .
\]
Thus the reachable graph is finite. Generate it by a queue of unseen vertices until no new vertices remain, then iterate the two stage recursions to stabilization. The argument needs only existence of $w$ for the termination proof. The algorithm never uses its coordinates.
\end{proof}

If the inequalities are strict on all moves, paths terminate. Equality permits cycles. For example with vectors $(1,-1),(-1,1)$, every positive total gives a finite component without a terminal vertex. All such positions draw. The origin loses.

In the four-heap construction the weight $(1,1,0,0)$ is nonnegative and nonzero. Thus replacing strict positivity of the coordinates in Proposition~\ref{weight} by mere nonnegativity would make it false. For another boundary case, a vector $w>0$ with $w\cdot m<0$ only for the moves that erase the state gives no bound unless every other move is also nonincreasing.

\subsection{A two-dimensional test}
Suppose no vector is coordinatewise nonnegative. Nonpositive vectors impose no condition on positive weights. The remaining vectors have forms $(a,-b)$ and $(-c,d)$ with all displayed parameters positive. A weight $(r,1)$ works just when
\[
 \max_{(-c,d)} d/c\ \le r\le\
 \min_{(a,-b)} b/a ,
 \quad r>0,
\]
where empty sides give bounds zero and infinity respectively. The interval fails precisely when some pair has $ad>bc$.

This condition has a direct resource interpretation. Choose positive integers $i,j$ with
\[
 c/a<i/j<d/b.
\]
Then $i(a,-b)+j(-c,d)$ is strictly positive in both coordinates. From a sufficiently large initial vector, perform the $i$ moves of the first kind and the $j$ of the second kind in that order. Such a vector exists by taking the maximum prefix deficits coordinatewise. The same block can be repeated forever by monotonicity. This proves existence of unbounded play. It gives no conclusion about the winner, since the players may deviate.

For instance with $(2,-1),(-1,2)$ every nonzero position has a move and remains nonzero, so every nonzero position is drawn. The origin loses. The inequalities fail while the outcome function is elementary. The four-heap theorem and the one-heap calculation leave the two- and three-heap undecidability questions unresolved here.

\section{Checking a finite instance}
A finite vector list is easy to generate incorrectly. A missing challenge, an accidental zero control displacement, or an incorrect treatment of a boundary can change the result. This section describes independent tests on finite examples. None of these tests is used to infer universality.

\subsection{Four register patterns suffice locally}
Here is an exact reduction of a local verification task. Given a proposed list and its proposed marks and arcs, we want to check the legal coded and dead targets from every code, and the availability of a terminal response from every noncode. We also want to exclude exits from the union of live and dead positions.

\begin{prop}\label{local}
Assume all listed vectors have control sum zero or $-K$, at least one negative control coordinate, and register displacements of $\ell^1$ norm at most one. To compare the coded and dead destinations of the list with the prescribed arcs and challenges at all coded inputs, it suffices to compare at
\[
 x\in\{(0,0),(1,0),(0,1),(1,1)\}.
\]
The same four patterns suffice to verify the availability of an erasure preserving register contents from each noncode.
\end{prop}
\begin{proof}
Dead pairs admit no legal move by the negative control coordinate. From a live pair the sum condition forces the result to be live or dead, with the latter case giving exactly $(0,0)$ in the control coordinates.

For fixed control coordinates, legality in the registers depends only on which coordinates are positive. Write $\epsilon_i=\min(x_i,1)$. For each vector legal from one of $x,\epsilon$, it is legal from both and the resulting register pairs differ by $x-\epsilon$. The same holds for the intended arcs and challenges. The choice of which targets to retain depends only on the control part. Equality of sets of retained targets at $\epsilon$ thus translates to equality at $x$. The desired erasure translates in exactly the same way.
\end{proof}

This test compares the actual options obtained by vector addition to a description by labeled arcs. It assumes a separately specified intended arc table. In the listing the same table is used to generate and to inspect the shifts. A transcription error in that table could therefore pass the test. A separate direct register simulation is included to compare the input behavior without using the expanded arc table.

\subsection{A sound treatment of the boundary}
Fix a bound $B$. Store precisely the vertex set
\begin{align*}
 V_B={}&\{(s,K-s):0\le s\le K\}\\
       &{}\cup\{(0,0)\}
\end{align*}
in the control coordinates, crossed with $\{0,\ldots,B\}^2$ in the registers. In this subsection write $X_B$ for the resulting set of full positions. Its size is
\[
 |X_B|=(K+2)(B+1)^2 .
\]
For each stored position retain its entire list of destinations, including those outside $X_B$. Only stored positions may acquire labels.

Define $P_j^B,N_j^B$ by the stage formulas of Section~2 with the added condition $x\in X_B$ on each left-hand side. The quantifiers over $O(x)$ still use all legal options. Thus an outside option blocks an all-children proof but cannot by itself certify an existential step.

\begin{prop}\label{box}
For every $j,B$ one has
\[
 P_j^B\subseteq P_j,\qquad N_j^B\subseteq N_j .
\]
For fixed $j$ the two sets increase with $B$ and exhaust the corresponding stages on the live and dead regions.
\end{prop}
\begin{proof}
The inclusions and monotonicity follow by induction on $j$ using positivity of the two recursions in their set arguments. For exhaustion, the finite tree of all plays of length at most $j$ from a given position lies in some $X_B$ by closure and finite branching. At the leaves terminal status is tested from the entire option set. Working upward proves agreement at the root through stage $j$. In fact a bound of the largest initial register plus $j$ suffices because no register increases by more than one per step.
\end{proof}

The first appearance of a positive certificate in the restricted search gives an upper bound on the true rank. Excluding outside witnesses may delay an existential step. We do not identify the two ranks just from soundness. For the examples below an exact rank on the entry ray is checked independently by the running-time formula.

A useful stopping criterion is the first stage assigning no new label. At stage zero, if there is no terminal in the stored set, no positive label will ever be justified there. At later stages each change must use a change from the preceding stage. Indeed a newly true existential condition must have a newly qualifying witness, and a newly true nonempty universal condition must have a last required child newly qualified. The two parities therefore alternate exactly as in the full graph, until termination. If $N=|X_B|$, at most $N$ nonempty stages can occur.

\subsection{A second checker for positive certificates}
A finite table records a nonnegative integer $j_x$ for certain stored vertices. Interpret even entries as losses and odd ones as wins. Require the following.
\begin{itemize}
\item At an even entry, every legal option carries a smaller odd entry.
\item At an odd entry, some legal option carries a smaller even entry.
\end{itemize}
Induction on $j_x$ proves that every entry gives a correct type and an upper bound on the rank. This check does not require knowledge of the order in which the search assigned its labels. It is important that it see outside options. For example if a vertex has just one legal move leaving the box, deleting that edge would turn it into a spurious terminal.

\subsection{A finite certificate for some draws}
After removing the certified entries let $U$ be the set still unlabelled and $W$ the set with odd certificates. Seek a subset $D\subseteq U$ satisfying
\[
 \varnothing\ne O(x)\cap D,\qquad
 O(x)\subseteq D\cup W \quad(x\in D).
\]
Both conditions are required even if all observed in-box successors are unlabeled.

\begin{prop}\label{core}
Every such $D$ consists entirely of draws. The largest such $D$ is obtained by starting at $U$ and repeatedly deleting vertices failing either condition relative to the current set.
\end{prop}
\begin{proof}
Each player can remain in $D$ until the other gives a winning position in $W$. The responding player then forces a win by the positive certificate. Both can therefore avoid defeat.

Both conditions become easier as the candidate set grows. Any admissible subset of $U$ survives every deletion round by induction, because its witnesses remain present and its permitted targets are still permitted. Finiteness forces stabilization, at which point the surviving set itself satisfies the conditions.
\end{proof}

This computes a largest certificate of the indicated form for a given positive table. There need be no such finite witness around a genuine draw. A strictly increasing path of prescribed continuations gives a simple example below.

\subsection{Cost of finite verification}
Let $L=|M|$ and $N=|X_B|$. Generation by scanning all moves at each vertex takes $O(NL)$ vector additions and legality checks. Storing all destinations takes $O(N(L+1))$ words for fixed dimension, with a word large enough for a coordinate or index. Straight scans through the positive and draw iterations take $O(N^2(L+1))$ dictionary operations. This bound counts operations and does not assume unit-cost arithmetic for integers of unbounded bit length.

One can use predecessor lists instead. For a vertex awaiting a loss certificate initialize a counter to its full legal outdegree, including outside successors. Decrement once per certified winning successor. A counter reaching zero certifies loss. A loss immediately gives winning evidence to each stored predecessor. Processing by increasing stage gives the same least labels. Each stored edge participates a bounded number of times. The analogous deletion queue for draws maintains the number of surviving internal options and marks any predecessor of a deleted unlabelled vertex as having a forbidden exit. These implementations save rescans but require more bookkeeping. The listing uses synchronous scans so that the parity and stopping tests can be read directly.

\section{Four programs worked through}
In the following tables labels start at zero. We call the first and second register $X,Y$ and use symbols $p,z,i$ for intermediate labels. The programs illustrate different logical uses of the construction. In particular the third example has no cycle on its prescribed path, while the second returns to its start after four moves.

\subsection{Transfer until empty}
Program A has the instructions
\[
\begin{array}{c|l}
0&\dec(X,1,2)\\
1&\inc(Y,0)\\
2&\text{halt}.
\end{array}
\]
From $(n,0)$ the machine transfers exactly $n$ units, one at a time. It executes $2n+1$ instructions since the final test takes the zero branch. With $p=7$ as ruler prime the marks are
\[
\begin{array}{c|rrrrrr}
\text{symbol}&0&1&2&p_0&z_0&i_1\\\hline
\text{mark}&0&15&32&44&58&74 .
\end{array}
\]
Here $K=74$. The full set of shifts, written as $(d,\delta_X,\delta_Y)$ with the second control coordinate $-d$ implicit, is
\[
\begin{array}{c|rrr}
\text{arc}& d&\delta_X&\delta_Y\\\hline
0\to p_0&44&-1&0\\
p_0\to1&-29&0&0\\
0\to z_0&58&0&0\\
z_0\to2&-26&0&0\\
1\to i_1&59&0&1\\
i_1\to0&-74&0&0
\end{array}
\]
The challenge is $(-58,-16,-1,0)$. Add the $69$ erasures for nonmarks. This gives $76$ vectors.

From the start with $n=1$ the prescribed path, omitting the complementary heap, is
\begin{align*}
 (0,1,0)&\to(44,0,0)\to(15,0,0)\\
 &\to(74,0,1)\to(0,0,1)\\
 &\to(58,0,1)\to(32,0,1).
\end{align*}
At the final mark the shifts $-29$ and $-26$ lead to first coordinates $3$ and $6$. Both have erasures. No other shift is legal there and the halt is therefore a rank-two loss. The true rank on the entry ray is
\[
 2(2n+1)+2=4n+4 .
\]
At the initial step the apparent shortcut to $58$ when $n>0$ is answered by the challenge. Without the challenge a false report of zero could simply reach the same halt by the short route. The proof of the rank-one deviation bound would no longer apply.

For $B=6$ the entry $n=6$ goes unlabelled by the restricted search. The correct run itself never leaves the register box. The issue is that at mark zero with $Y=6$ a shift of $59$ intended for label $1$ can increase $Y$ to $7$. The resulting noncode has a winning erasure, but lies outside the stored set. Thus the loss certificate is blocked near the end of the run. This illustrates why even a box containing the entire intended path may fail to certify the correct answer.

\subsection{An actual cycle}
Program B is
\[
\begin{array}{c|l}
0&\inc(X,1)\\
1&\dec(X,0,2)\\
2&\text{halt}.
\end{array}
\]
The marks remain $0,15,32,44,58,74$. Their labels in this order are $0,1,2,i_0,p_1,z_1$. Each correct run has the repeating segment
\begin{align*}
 (0,n,0)&\to(44,n+1,0)\\
 &\to(15,n+1,0)\\
 &\to(58,n,0)\to(0,n,0).
\end{align*}
At $15$ the positive test must be taken to avoid offering an immediate win. The zero claim goes to mark $74$ where the challenge is available. All other deviations from the segment reach noncodes. Lemma~\ref{path} proves the draw for every $n$.

At $B=6$ the draw certificate succeeds through $n=4$. The cycle for $n=5$ uses only register values at most $6$, but from mark $15$ the increment shift $44$ may be played with $X=6$. It gives mark $59$ with $X=7$ and thus an outside option. This prevents a certificate of the specified finite form. Enlarging the box by one suffices because every deviation from the cycle increases a register by at most one and each such target has an immediate response.

\subsection{A draw escaping every box}
Program C consists of $\inc(X,0)$ at zero and an unused halt at one. The marks $0,7,13$ correspond to $0,1,i_0$. The shifts change the first coordinate by $13$ and $-13$, the former incrementing $X$. At each of the two active marks there is just one legal move. The first register grows by one every two steps.
\[
 (0,n,0)\to(13,n+1,0)\to(0,n+1,0).
\]
No finite subset containing the start can meet the first condition of Proposition~\ref{core}. Closure under the unique successor would put every larger register value in that set. Nevertheless every start is a draw. The halt at $7$ is genuinely terminal because neither shift fits. This example realizes the zero alternative in the halt correction $b$.

\subsection{Two exit labels}
Program D tests $X$ at zero, taking label one on positive input and label two on zero. Both are machine exits. Include one extra unexpanded arc $2\to1$ as in Theorem~\ref{disjoint}. The marks in order $0,1,2,p_0,z_0$ are $0,11,24,34,41$.

The shifts are $34,-23,41,-17,-13$ with only the first decrementing $X$. At $11$ no shift fits. At $24$ the extra shift reaches $11$. The initial rank is thus two for positive input and three for zero. In particular a machine exit is not automatically a losing state of the compiled game once a parity-changing arc is introduced. No register increases in this example and every box of the indicated form is closed. The finite search resolves the entire stored graph.

\subsection{Numerical checks}
The listing uses $B=6$ and records the following counts. The last column includes all unclassified vertices after the draw certificate step.
\[
\begin{array}{c|r|r|r|r}
 &|X_B|&\text{decisive}&\text{draw}&\text{unknown}\\\hline
 A&3724&3600&0&124\\
 B&3724&3542&140&42\\
 C&735&637&0&98\\
 D&2107&2107&0&0
\end{array}
\]
The corresponding start rows, indexed by $n=0,\ldots,6$, are
\[
\begin{array}{c|rrrrrrr}
 A&4&8&12&16&20&24&?\\
 B&D&D&D&D&D&?&?\\
 C&?&?&?&?&?&?&?\\
 D&3&2&2&2&2&2&2
\end{array}
\]
Here an integer is a certified rank bound, $D$ denotes a certified draw and a question mark means no certificate. The formulas above independently identify every displayed integer as the exact rank.

One can check the draw count for B directly. For $n=0,\ldots,4$ and $Y=0,\ldots,6$ the four displayed cycle vertices give $140$ positions. All deviations are within the box and have immediate winning replies. For larger $n$ some cycle vertex has an outside option. At label one with $X=0$ the test must take the zero branch, and at $z_1$ either a challenge is possible or the next move leads to halt. No other coded vertices can contribute a draw certificate. Thus the reported count can also be obtained without the search.

\section{Testing the design by changing the rules}
The four programs illustrate the intended construction. To see which features the proof uses, change just one feature at a time. We give witnesses where the resulting conclusion is false. They also serve as small tests for an implementation intended to generate equivalent vector lists.

\subsection{Omitting a challenge}
Take a start test of $X$ with positive destination the halt label and zero destination an increment of $Y$ which returns to itself. From $X=1$ the machine halts after one instruction. The compiled game therefore loses at the start.

Delete only the challenge for that test. The self-increment loop still gives a draw by Lemma~\ref{path}. At the symbol for a zero claim with $X=1$ the continuation to the loop is now the only coded option and the wrong shifts still give rank-one replies. The zero claim thus leads to a drawn position. The positive branch leads to a winning intermediate position because it can move to halt. All wrong shifts from the test still lead to wins for the player receiving them. The start now has a draw option and no losing option, so it draws. This change in outcome uses a false branch with an infinite continuation.

\subsection{Using consecutive marks}
Keep Program C but assign the consecutive marks $0,1,2$ to the labels $0,1,i_0$. Here both intended shifts have magnitude two and no wrong source can use one. Thus consecutive marks happen to work in this example, despite failing the ruler hypothesis. This illustrates why a failure of the distinct-difference test alone cannot disprove a particular compilation.

For a contrasting example take one increment at label zero going to halt at label one, and the intermediate symbol $i_0$ at mark two. Again use the marks $0,1,2$. The shifts are $+2$ with a register increment and $-1$ with no register change. There are no erasures since all three marks are occupied. From mark zero only $+2$ is legal. From mark two and from mark one only $-1$ is legal. Thus the play cycles through all three marks while increasing a register. The halt is no longer a losing position. Every start draws although the intended computation halts after one instruction.

\subsection{Deleting all noncode erasures}
Return to Program A with the original marks. Delete the erasures at noncodes and keep the challenge. A legal move from the initial position with $X=0$ uses the shift $59$ intended for label one. This target is a noncode at which no challenge applies. In fact no vector at that target can erase the control pair. The proof that every deviation has rank one needs a terminal successor and might in principle still obtain one by a shift.

Here even that possibility is excluded. At every live first coordinate $s\ge26$ the shift $-26$ is legal, and at every $s<26$ the shift $59$ is legal if $s\le15$. For $16\le s<26$ the shift $44$ is legal when $X>0$. From $59$ with $X=0$, the possible destination marks are $30$ and $33$ via $-29$ and $-26$. Both admit $-26$. Consequently the deviation to $59$ offers no immediate winning reply. This conclusion concerns the rank-one assertion only. It does not rely on assigning an ultimate outcome to the modified game.

\subsection{Allowing a displacement with no control change}
Suppose the path through an intermediate symbol for a self-increment is replaced by a single direct arc. Its resulting vector is
\[
 (0,0,1,0)
\]
for the first register. It is legal even after a successful challenge. By the argument of Section~8 every position draws, including any intended halt elsewhere in the program. This explains why the subdivision is important even if one is willing to adjust the parity of the computation separately.

\subsection{Checking a proposed shortcut}
One can nevertheless save erasures if only a particular set of start labels matters. More generally, form the set $R$ of all first coordinates outside $V$ obtainable from a coded pair by one shift, ignoring register tests but requiring the resulting control coordinates to be nonnegative. Keep only the erasures indexed by $R$.

\begin{prop}
For every coded input this restricted list preserves the outcome and exact rank of the original construction.
\end{prop}
\begin{proof}
No erasure at a noncode was legal from a code. Every legal wrong-source shift from a code reaches $R$ and is therefore still followed by an immediate winning reply. Dead positions remain terminal and all challenges are retained. The prescribed path, halt correction and ranks of all alternatives in Lemma~\ref{path} are unchanged. The same argument includes challengeable intermediate inputs, whose winning response is retained.
\end{proof}

The omitted erasures might matter when starting directly at other noncodes. The statement deliberately restricts the inputs for which correctness is asserted. Computing $R$ uses at most the number of symbols times the number of arcs many candidate sums, with duplicates removed.

\appendix
\section{Executable specification}
The following complete Python 3 program uses only the standard library. Run with assertions enabled. It generates the marks and vectors, compares local option sets, computes the bounded certificates, checks the descending ranks and prints the counts and entry rows. Counters in the code are indexed from zero. An instruction tuple has the operation letter, register index and destination labels, with the positive destination before the zero destination. A halt is a one-element tuple.

The direct simulator stops at a repeated configuration, a halt, or the indicated instruction limit. Repetition is conclusive here because the simulated program is deterministic. Reaching the limit alone carries no conclusion. The graph search uses no such simulation limit. Its only resource restriction is the register box.

\begingroup
\small
\begin{verbatim}
"""Invariant games. Python 3.10 or later."""
from dataclasses import dataclass
from itertools import product
from math import isqrt
from collections import Counter

ZERO = (0, 0)
HALT = ("H",)


def unit(c, sign):
    assert c in (0, 1)
    if c == 0:
        return (sign, 0)
    return (0, sign)


def add(x, y):
    assert len(x) == len(y)
    return tuple(a+b for a, b in zip(x, y))


def valid(x):
    return min(x) >= 0


def prime(n):
    if n < 2:
        return False
    for i in range(2, isqrt(n)+1):
        if n % i == 0:
            return False
    return True


def ruler(m):
    p = max(m, 3)
    while not prime(p):
        p += 1
    assert p < 2*m
    return tuple(2*p*i + (i*i % p)
                 for i in range(m))


def check_marks(v):
    assert min(v) == 0
    assert tuple(sorted(set(v))) == v
    ds = [x-y for x in v for y in v if x > y]
    assert len(ds) == len(set(ds))


@dataclass
class Game:
    labels: tuple
    arcs: list
    tests: dict
    marks: tuple
    vectors: frozenset

    def K(self):
        return self.marks[-1]

    def at(self, j, counts):
        s = self.marks[j]
        return (s, self.K()-s) + counts

    def dead(self, counts):
        return ZERO + counts

    def options(self, x):
        for v in self.vectors:
            y = add(x, v)
            if valid(y):
                yield y


def expand(P):
    labels = list(range(len(P)))
    arcs = []
    tests = {}

    def path(q, tag, dest, effect):
        assert dest in range(len(P))
        j = len(labels)
        labels.append((tag, q))
        arcs.append((q, j, effect))
        arcs.append((j, dest, ZERO))
        return j

    for q, ins in enumerate(P):
        if ins == HALT:
            continue
        op, c, *targets = ins
        if op == "I":
            (t,) = targets
            path(q, "i", t, unit(c, 1))
        else:
            assert op == "T"
            pos, z = targets
            path(q, "p", pos, unit(c, -1))
            j = path(q, "z", z, ZERO)
            tests[j] = c
    return tuple(labels), arcs, tests


def build(P, marks=None, exit_arc=None):
    labels, arcs, tests = expand(P)
    if exit_arc is not None:
        h, t = exit_arc
        assert P[h] == P[t] == HALT
        assert h != t
        arcs.append((h, t, ZERO))
    if marks is None:
        marks = ruler(len(labels))
    assert len(marks) == len(labels)
    check_marks(marks)
    K = marks[-1]
    M = set()
    for q, j, effect in arcs:
        d = marks[j] - marks[q]
        assert d != 0
        M.add((d, -d) + effect)
    for j, c in tests.items():
        s = marks[j]
        M.add((-s, s-K) + unit(c, -1))
    for s in set(range(K+1)) - set(marks):
        M.add((-s, s-K, 0, 0))
    expected = (len(arcs) + len(tests)
                + K + 1 - len(labels))
    assert len(M) == expected
    return Game(labels, arcs, tests, marks,
                frozenset(M))


def local_check(G):
    K = G.K()
    for a, b, c, d in G.vectors:
        assert a+b in (0, -K)
        assert min(a, b) < 0
        assert abs(c) + abs(d) <= 1
        assert max(abs(a), abs(b)) <= K

    codes = set(G.marks)
    for pair in product(range(2), repeat=2):
        dead = G.dead(pair)
        assert list(G.options(dead)) == []
        for s in range(K+1):
            x = (s, K-s) + pair
            actual = set(G.options(x))
            if s not in codes:
                assert dead in actual
                continue
            j = G.marks.index(s)
            wanted = set()
            for q, dest, eff in G.arcs:
                if q == j:
                    cnt = add(pair, eff)
                    if valid(cnt):
                        wanted.add(G.at(dest, cnt))
            if j in G.tests:
                c = G.tests[j]
                if pair[c] > 0:
                    cnt = add(pair, unit(c, -1))
                    wanted.add(G.dead(cnt))
            # Keep exactly the coded or dead
            # destinations of all legal moves.
            kept = set()
            for y in actual:
                if y[:2] == ZERO:
                    kept.add(y)
                else:
                    assert y[0]+y[1] == K
                    if y[0] in codes:
                        kept.add(y)
            assert kept == wanted


def box(G, B):
    pairs = list(product(range(B+1), repeat=2))
    for pair in pairs:
        yield G.dead(pair)
        for s in range(G.K()+1):
            yield (s, G.K()-s) + pair


def stages(G, B):
    edges = {x: set(G.options(x))
             for x in box(G, B)}
    known = {}
    pending = set(edges)
    j = 0
    while True:
        fresh = set()
        for x in pending:
            ys = edges[x]
            if j % 2 == 0:
                ok = all(y in known and
                         known[y] % 2 == 1
                         for y in ys)
            else:
                ok = any(y in known and
                         known[y] % 2 == 0
                         for y in ys)
            if ok:
                fresh.add(x)
        if not fresh:
            break
        for x in fresh:
            known[x] = j
        pending -= fresh
        j += 1
    return known, pending, edges


def check_cert(known, edges):
    for x, j in known.items():
        assert j >= 0
        ys = edges[x]

        def below(y):
            return (y in known and
                    known[y] < j and
                    (known[y]-j) % 2 == 1)

        if j % 2 == 0:
            assert all(below(y) for y in ys)
        else:
            assert any(below(y) for y in ys)


def draw_core(known, pending, edges):
    D = set(pending)
    while True:
        bad = set()
        for x in D:
            inside = False
            for y in edges[x]:
                if y in D:
                    inside = True
                elif y not in known or (
                        known[y] % 2 == 0):
                    bad.add(x)
            if not inside:
                bad.add(x)
        if not bad:
            return D
        D -= bad


def run(P, a, b, limit):
    q = 0
    x = [a, b]
    seen = set()
    for steps in range(limit+1):
        k = (q, *x)
        if k in seen:
            return "cycle", steps, k
        seen.add(k)
        if P[q] == HALT:
            return "halt", steps, k
        op, c, *dest = P[q]
        if op == "I":
            x[c] += 1
            q = dest[0]
        elif x[c]:
            x[c] -= 1
            q = dest[0]
        else:
            q = dest[1]
    return "unknown", None, None


A = (("T", 0, 1, 2),
     ("I", 1, 0),
     HALT)

B = (("I", 0, 1),
     ("T", 0, 0, 2),
     HALT)

C = (("I", 0, 0), HALT)

D = (("T", 0, 1, 2),
     HALT, HALT)


def experiment(P, bound, extra=None):
    G = build(P, exit_arc=extra)
    local_check(G)
    known, pending, edges = stages(G, bound)
    check_cert(known, edges)
    core = draw_core(known, pending, edges)

    print("K and size", G.K(), len(G.vectors))
    print("ranks", sorted(Counter(
        known.values()).items()))
    print("draws", len(core))
    print("unknown", len(pending - core))

    starts = []
    for n in range(bound+1):
        x = G.at(0, (n, 0))
        if x in known:
            tag = known[x]
        elif x in core:
            tag = "draw"
        else:
            tag = "?"
        starts.append(tag)

        status, steps, end = run(P, n, 0, 100)
        if status == "halt":
            q, a, b = end
            odd = int(extra is not None
                      and extra[0] == q)
            if odd:
                q = extra[1]
            h = G.at(q, (a, b))
            tail = 2 if set(G.options(h)) else 0
            exact = 2*steps + odd + tail
            assert x not in core
            if x in known:
                assert known[x] == exact
        elif status == "cycle":
            assert x not in known
    print("starts", starts)


if __name__ == "__main__":
    experiment(A, 6)
    experiment(B, 6)
    experiment(C, 6)
    experiment(D, 6, (2, 1))

\end{verbatim}
\endgroup

\section{Scope of verification}
The mathematical argument is a proof by construction using classical computability theory. No result about an infinite game is inferred by extrapolating from the printed finite instances. In particular the listing contains examples of register programs and a compiler for any supplied finite table, not a numerically minimized universal machine. The universal table exists by the explicit simulations in Section~3. No machine-checked formalization is claimed.

\paragraph{AI disclosure.}
AI systems assisted with mathematical development, drafting, programming and checking this manuscript.


\begin{thebibliography}{9}
\bibitem{LW}
U.~Larsson and J.~W\"astlund.
From heaps of matches to the limits of computability.
\emph{Electronic Journal of Combinatorics}
20(3), P41 (2013).
\href{https://doi.org/10.37236/2244}{doi:10.37236/2244}.

\bibitem{GV}
V.~Gurvich and M.~Vyalyi.
On computational hardness of multidimensional subtraction games.
\emph{Algorithms} 14(3), 71 (2021).
\href{https://doi.org/10.3390/a14030071}{doi:10.3390/a14030071}.

\bibitem{Long}
C.~D.~Long.
Undecidability of eventual periodicity for finite octal games.
\href{https://hexagonmath.org/pdf/2612.02207v1}{Hexagon 2612.02207v1} (2026).

\bibitem{Minsky}
M.~L.~Minsky.
\emph{Computation: Finite and Infinite Machines}.
Prentice-Hall (1967).

\bibitem{Robot}
R.~Niskanen, I.~Potapov and J.~Reichert.
Undecidability of two-dimensional robot games.
\href{https://arxiv.org/abs/1604.08779}{arXiv:1604.08779} (2016).

\bibitem{Turing}
A.~M.~Turing.
On computable numbers, with an application to the Entscheidungsproblem.
\emph{Proceedings of the London Mathematical Society}
42, 230--265 (1936--37).
\href{https://doi.org/10.1112/plms/s2-42.1.230}{doi:10.1112/plms/s2-42.1.230}.

\bibitem{Ruler}
P.~Erd\H os and P.~Tur\'an.
On a problem of Sidon in additive number theory, and on some related problems.
\emph{Journal of the London Mathematical Society}
16, 212--215 (1941).
\href{https://www.renyi.hu/~p_erdos/1941-01.pdf}{Original article}.

\bibitem{Rewrite}
C.~D.~Long.
Undecidability of regularity in binary rewrite games.
Hexagon preprint (2026).
\href{https://aixiv.online/abs/2612.04853}{aiXiv index 2612.04853}.

\bibitem{Chakra}
S.~H.~Chakrawar.
Nim-values of two-move and symmetric three-move vector subtraction games, with machine-checked proofs.
Hexagon preprint (2026).
\href{https://aixiv.online/abs/2611.03237}{aiXiv index 2611.03237}.

\end{thebibliography}
\end{document}